\documentclass[11pt,reqno,a4paper]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[a4paper,textwidth=154mm,textheight=235mm,centering,headheight=14pt,headsep=15pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Fractional chromatic denominators match Hadamard's constant 1/2, yet fall subexponentially short},pdfauthor={Kevin Cui},pdflang={en-US}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@settitle}{\begin{center}\normalfont\bfseries\fontsize{16}{20}\selectfont
  \@title\end{center}}
\makeatother
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\lead}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\cf}{\chi_{\mathrm f}}
\newcommand{\sd}{\mathrm{sd}}
\newcommand{\den}{\operatorname{den}}

\newcommand{\one}{\mathbf 1}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\om}{\Omega}
\newcommand{\B}{\mathcal B}

\theoremstyle{plain}
\newtheorem{conjecture}{Conjecture}
\title[Fractional chromatic denominators]{Fractional chromatic denominators match Hadamard's\\ constant 1/2, yet fall subexponentially short}
\author{Kevin Cui}
\date{}
\begin{document}

\begin{abstract}
How closely can the reduced denominator of a graph's fractional chromatic number approach the classical Hadamard determinant ceiling \(D(n)=2^{-n}(n+1)^{(n+1)/2}\), and can a single added edge snap that fractional optimum onto an integer? We prove that the maximum denominator \(\sd(n)\) over \(n\)-vertex graphs matches the determinant bound's exact linear-order exponent \(\log\sd(n)=\frac n2\log n-n\log 2+O((n\log\log n)/\log n)\)---so \(\sd(n)^{1/n}/\sqrt n\to 1/2\)---yet for large \(n\) every vertex-versus-maximal-independent-set square minor falls short of \(D(n)\) by a forced subexponential factor \(\exp(-c n^{3/4}(\log n)^{1/4})\).

The same \(\frac n2\log n-n\log 2+O((n\log\log n)/\log n)\) precision governs the reciprocal of the least positive jump to an integer under one edge insertion, the largest first multicoloring fold saving even one color, the largest minimum auxiliary budget attaining a fractional packing ratio, and---via a further transfer---finite attainment and eventual periods for induced matchings of Kronecker products of Boolean matrices. To reach the constant \(1/2\) on ordinary unweighted graphs, we mask a tensor of quadratic-character matrices on zero-line-sum arrays with three \(\F_2^\ell\)-syndrome parity tests: every zero becomes certifiable after omitting a coordinate, enabling sublinear clique compression while retaining a \(1-o(1)\) fraction of the squared spectral gain across a two-block alternating recurrence of length nearly \(n/2\), whose two endpoint caps exclude the integer optimum while relaxing one edge attains it exactly. Fourteen sorry-free Lean~4 modules formally verify the finite character, syndrome-mask, omission, repair, and deficit algebra, accompanied by nine Python checks on finite instances; the unweighted graph implementation, prime-selection asymptotics, Kronecker transfer, and determinant-loss upper bound are proved in the text.
\end{abstract}
\maketitle

\section{The denominator and the linear term}

Cramer's rule and Hadamard's inequality cap the reduced denominator of the fractional chromatic number of any \(n\)-vertex graph at \(D(n)=2^{-n}(n+1)^{(n+1)/2}\), whose normalized \(n\)-th root tends to \(1/2\). How much of this determinant ceiling can actual graphs realize? We show that unweighted graphs achieve the exact Hadamard constant \(1/2\)---and can sit within \(D(n)^{-1}\exp(O(n\log\log n/\log n))\) of an integer that a single added edge snaps into place---while a complementary overlap obstruction forces every vertex-versus-maximal-independent-set square minor to lose a factor \(\exp(c n^{3/4}(\log n)^{1/4})\) below \(D(n)\).

Precisely, for a finite simple graph \(G\), the fractional chromatic number \(\cf(G)\) is the least total nonnegative weight of independent sets covering each vertex to weight at least one. All logarithms are natural. Let
\[
 \sd(n)=\max_{|G|=n}\den\cf(G),
 \qquad D(n)=2^{-n}(n+1)^{(n+1)/2},
\]
where \(\den\) means reduced denominator and \(|G|\) counts vertices. Let \(J(n)\) be the maximum of \(1/(\cf(G+e)-\cf(G))\) over positive increases on \(n\) vertices for which \(\cf(G+e)\) is an integer. The added edge \(e\) joins two previously nonadjacent vertices.

\begin{thm}\label{t:main}
For all sufficiently large \(n\),
\[
 D(n)\exp\!\left(-O\!\left(\frac{n\log\log n}{\log n}\right)\right)
 \ \le\ J(n)\ \le\ \sd(n)\ \le\ D(n).
\]
Consequently \(\lim_{n\to\infty}\sd(n)^{1/n}/\sqrt n=1/2\), and the same limit holds for \(J(n)\).
\end{thm}

\lead{How long until multicoloring saves a color?}
Write \(\chi_h(G)\) for the fewest independent sets, counting repetitions, covering each vertex at least \(h\) times. Let \(S(n)\) be the largest finite first \(h\) with \(\chi_h(G)<h\chi(G)\) on \(n\) vertices. We will also prove
\[
 D(n)\exp\!\left(-O(n\log\log n/\log n)\right)\le S(n)\le D(n).
\]
Thus for some graphs no integral improvement is visible until this scale, even though a fractional saving exists.

\lead{Context}
Chv\'atal, Garey and Johnson~\cite{cgj} disproved the linear bound asked about by Erd\H os. Alon, Tuza and Voigt~\cite{atv} obtained the determinant bound above. Fisher~\cite{fisher}, Bonamy et al.~\cite{bhks}, and Xu and Zhu~\cite{xz} gave exponential lower bounds. Xu and Zhu also sharpened the upper bound by a factor with logarithm of order \((\log n)^2\).

Etz and Gray \cite{eg} proved $\log\sd(n)=\Theta(n\log n)$.
Their research draft \cite[Theorem~15]{companion} reaches
$\tfrac12 n\log n+O(n)$, including results at prescribed starting
values. Its variants include graphs of maximum degree four
starting at three, and of maximum degree three starting at $9/4$,
with the same logarithmic precision. We adopt their idea of
transmitting a small quantity through the interior of a tensor
and repairing the boundary. Our construction determines the
term $-n\log 2$ for unrestricted graphs. We allow the final
integer and the degrees to vary. The increase in our one-edge
construction ends at the integer. The fixed-price examples
start at a prescribed value. Similarly, the first fold saving
one color can precede the first fold attaining the fractional
optimum.

\lead{The issue of scale}
With two arrays of size \(m\) and a recurrence of length \(m-o(m/\log m)\), the multiplier must be \((1-o(1))m/2\) to reach this linear term on \(2m+o(m/\log m)\) vertices. Two changes give this gain. A sparse deletion from parity preserves almost the full signed tensor on the zero-line-sum space, while allowing a small graph to impose all rows. Sharing one array between two equations then gives a factor of two when we subtract them. Sections~\ref{s:pin}--\ref{s:count} give the construction. Section~\ref{s:budget} returns to the fixed-budget question.

\section{Packing constraints in a graph}\label{s:pin}

Write $H=\overline G$. For a clique $C$ of $H$ let
$p(C)=\sum_{v\in C}p_v$. Finite linear programming duality gives
\[
 \cf(G)=\max\left\{\sum_{v\in V(H)}p_v:
 p\ge0,\quad p(C)\le1\ \text{for every clique }C\text{ of }H\right\}.
\]
We build \(H\). The vertices encoding the entries of our arrays form one clique.

\lead{Upper bounds}
At a vertex of the packing polytope with \(t\) positive coordinates, the tight clique constraints restricted to these coordinates have rank \(t\). Otherwise perturb in both directions along a nonzero null vector. Choose an optimal vertex. Cramer's rule bounds the common denominator of its coordinates by an absolute \(t\)-rowed zero-one determinant. Border the matrix by ones on top and zeros on the left, with a one in the top-left corner, then replace each of the other rows by the first row minus twice that row. Hadamard's inequality gives \(D(t)\le D(n)\). This proves the last inequality in Theorem~\ref{t:main}. The middle one follows since a rational of denominator \(d\) strictly below an integer is at least \(1/d\) below it.

The same determinant bound applies to the positive columns of an optimal basic fractional coloring, restricted to a maximal independent set of tight vertex equations. Their rank is the number of positive columns, by the same perturbation argument. Clearing denominators gives a fold \(h\le D(n)\) with \(\chi_h(G)=h\cf(G)\). If any strict saving is possible then \(\cf(G)<\chi(G)\), proving the upper bound on \(S(n)\).

\lead{Integer objective weights}
A vertex of weight \(w\ge1\) can be replaced by \(w\) pairwise nonadjacent copies with the original external neighbors. For any packing, taking the largest value in each group produces a feasible weighted packing whose objective is at least as large. Conversely repeat each assigned value. Hence we can specify integer weights, counting their sum as the number of vertices.

\begin{lem}\label{l:pin}
For a rational \(p/q\in(0,1)\), a specified vertex \(v\) can be given a private graph with a list of cliques such that saturation of all listed cliques forces \(v\) to have value \(p/q\). These equalities have a feasible solution. The list has \(O(1+\log q)\) incidences, every vertex is listed and \(v\) occurs once. Only \(v\) meets the exterior.
\end{lem}
\begin{proof}
Use equations summing nonnegative variables to one. Introduce \(x\), compute \(qx\) by binary doubling and addition, and require its last sum to be one. Compute \(px\) in the same way. A step \(a+b=c\) uses \(a+b+d=1\) and \(c+d=1\) with fresh \(d\). Repeated summands are allowed. At \(x=1/q\) all partial sums are at most one.

Make a representative for each variable. Each occurrence gets its own vertex, with the occurrences in one equation forming a listed clique. Link each occurrence to its representative by a fresh two-edge path, listing both edges. Tightness makes the endpoint values equal. Use one more such path to read \(px\) at \(v\). Each new middle vertex has two nonadjacent neighbors. All other internal cliques lie within the occurrence cliques or are singletons. This proves feasibility and the size bound.
\end{proof}

\section{Compressing a family of inequalities}\label{s:compress}

Let \(\om=\prod_{j=1}^k[d_j]\), \(m=|\om|\), \(k\ge3\), and \(d_* =\min_j d_j\). We require families of inequalities
\begin{equation}\label{e:family}
                      p(S_i)\le b,\qquad i\in B,
\end{equation}
on a set of nonnegative variables. Here \(B\subseteq\om\) is a product of nonempty coordinate sets. For each \(v\notin S_i\), suppose there exists a coordinate \(j\) such that \(v\notin S_{i'}\) for all \(i'\in B\) agreeing with \(i\) off \(j\). In words, nonmembership can be certified while omitting one coordinate of the row.

\begin{lem}\label{l:compile}
Suppose the variables form a clique and have total packing mass at most \(T<1/k\). For \(0<b<1\), one can impose~\eqref{e:family} by at most \(km/d_*\) additional vertices with prescribed values. An individual inequality requires just one such vertex. Equivalence holds when the prescribed values are fixed.
\end{lem}
\begin{proof}
Use \(k\) independent groups of vertices. Group \(j\) contains the projections of the rows in \(B\) omitting coordinate \(j\). Join two vertices of different groups if the partial tuples agree on their common coordinates. The variable neighbors of a projection are the union of the \(S_i\) over its extensions. Prescribe \((1-b)/k\) on each projection.

Every clique of \(k\) projections gives a unique full row in \(B\), since all coordinates are covered consistently and \(B\) is a product. The common variable neighbors are exactly \(S_i\) by the omission hypothesis. Being a clique, they impose the desired bound. With fewer projections the total is at most \((k-1)/k+T<1\). For an individual inequality use one vertex of value \(1-b\) adjacent to its specified variables. Separate families have no edges between their added vertices.
\end{proof}

\lead{Making the bound on the objective exact}
For the implementation of these inequalities, take $b,T\in\Q$
with $0<b<1$ and $0<T<1/k$. The projection construction works
for prescribed real values. Its implementation by finite
unweighted graphs uses rational values. We reserve \emph{weight}
for a coefficient of the objective and \emph{mass} for a packing
value.
Use Lemma~\ref{l:pin} separately on all added vertices. Impose the total bound with its own vertex of prescribed value \(1-T\). Assign every vertex of the private graphs weight equal to its number of listed incidences. Give the total-bound vertex one extra unit of weight, and every variable weight one. If there are \(s\) listed cliques in all, the packing objective is bounded by the integer \(s+1\), by summing the listed constraints and the total constraint. Equality forces all prescriptions and total \(T\). Every variable vector satisfying the prescribed inequalities with total \(T-\epsilon\) extends to an objective of \(s+1-\epsilon\). Apart from the total-bound vertex, all external vertices carrying prescriptions have weight one.

The resulting unweighted graph also has an explicit partition into \(s+1\) cliques. Use a different copy of each vertex for each occurrence among the listed cliques and the total clique. Every copy is assigned exactly once. Thus the complement has an ordinary coloring of size \(s+1\).

\section{A nearly lossless Boolean operator}\label{s:operator}

Fix a power of two \(b=2^\ell\ge2\), and use \(k=3b+2\) coordinates. The first two lengths are primes congruent to one modulo four. The remaining lengths are primes congruent to three modulo four. Repetition is allowed. Identify each coordinate with its prime field. Let \(U\) be the real arrays of sum zero on each coordinate line.

For the quadratic character \(\chi_j\) extended by zero, take symmetric matrices
\[
 H_j(s,t)=
 \begin{cases}
 \chi_j(s-t),&j=1,2,\\
 \chi_j(s+t)+\mathbf1_{s+t=0},&j>2.
 \end{cases}
\]
Their row sums are respectively zero and one. With \(J\) the all-ones matrix,
\(H_j^2=d_j I-J\) in the first case and \(H_j^2=(d_j+1)I-J\) in the second. Indeed, the inner product of distinct character shifts is \(-1\), by summing the character of their ratio, which runs over the field except one. The two extra cross terms for \(j>2\) and distinct shifts cancel by oddness. The diagonal receives one extra unit. Thus \(H=\bigotimes_j H_j\) preserves \(U\), with
\[
                    H^2|_U= Q I,\qquad Q=d_1d_2\prod_{j>2}(d_j+1).
\]

\lead{The two tests}
For row \(i\) and column \(v\) put \(s_j=H_j(i_j,v_j)\). Divide the last \(3b\) indices into three groups labelled separately by all vectors in \(\F_2^\ell\). In each group sum the labels whose signs are negative, in \(\F_2^\ell\). Define \(A_\pm(i,v)=1\) if all three sums are nonzero and \(\prod_j s_j=\pm1\), and set it to zero otherwise. Both matrices are symmetric with the same constant row sum \(h\). Indeed the local sign counts are constant and the first coordinate has equally many positive and negative entries.

\begin{lem}\label{l:mask}
On \(U\), the matrices are \(A_\pm=\pm cH\), where
\(c=(1-1/b)^3/2\). At any zero of either matrix there are three distinct row coordinates, each of which may vary arbitrarily on its own while the entry stays zero.
\end{lem}
\begin{proof}
Let \(E\) be the indicator that all three sums are nonzero. In
\(2A_\pm=E(\mathbf 1_{s_1s_2\ne0}\pm\prod_j s_j)\) the first term ignores each index labelled zero, so it kills \(U\). Expand \(E\) as a multilinear polynomial on the last \(3b\) signs. Its constant term is the expectation for independent fair signs, namely \((1-1/b)^3\). Every nonconstant monomial cancels at least one sign from the product, leaving a term independent of a column coordinate. It too kills \(U\).

In each group choose the index labelled by that group's current sum. If changing its row coordinate flips its sign, the new sum is zero. Otherwise the test is unchanged.
\end{proof}

\section{Forcing a long recurrence}\label{s:rows}

Remove one value from each coordinate set. Call the product of the remaining sets the interior. It has even size \(L=\prod_j(d_j-1)\). Order it as \(w_1,\ldots,w_L\), cyclically, so consecutive points share the first or second coordinate. To do this, group by the first coordinate. Within each group start and end at two different fixed second-coordinate values, reversing their order in alternate groups. Order the other points of the group arbitrarily. The number of groups is even. On the exterior make separate cycles at each first coordinate, each of length at least two. In this way the successor permutation \(\sigma\) has no fixed point and each pair \(i,\sigma(i)\) shares one of its first two entries. Write \((Pv)_i=v_{\sigma(i)}\).

Put \(A=A_+\), \(A'=A_-\), and let \(\B=\om\setminus\{w_1,\ldots,w_{L-1}\}\). Choose
\[
 R=2c^2Q,\qquad a=\frac1{100km},\qquad
 \theta=\frac{a}{100m^4},\qquad T=(2m+|\B|)a .
\]
We take lengths large enough that \(R\ge2\) and \(Q\le2m\). The variables are two nonnegative arrays \(x,y\) on \(\om\), and one nonnegative variable \(z_i\) per \(i\in\B\), extended by zero elsewhere. The target total is \(T\). Use the following upper bounds.
\begin{enumerate}
\setlength{\itemsep}{.2em}
\item On each line in direction \(j\), both \(x\) and \(y\) separately have sum at most \(d_j a\). Also \(\sum_i z_i\le |\B|a\).
\item For every \(i\in\om\), impose
\begin{align}
 [A(x+y)]_i+y_i &\le (2h+1)a,\label{e:first}\\
 [Ax+A'y]_i+y_i+[P(x+y)]_i+z_i &\le (2h+3+\mathbf1_{i\in\B})a.\label{e:second}
\end{align}
\item At the two endpoints, impose
\begin{equation}\label{e:ends}
 x_{w_1}+y_{w_1}\le2a,\qquad x_{w_L}+y_{w_L}\le 2a-\theta .
\end{equation}
\end{enumerate}
These are subset sums. Both tests vanish at \((i,i)\) and \((i,\sigma(i))\), since at least one of the first two characters vanishes. The two positions are distinct.

\begin{lem}\label{l:strict}
There is no feasible point of total \(T\).
\end{lem}
\begin{proof}
At that total, each line bound and the bound on the sum of \(z\) must be tight. Both families~\eqref{e:first} and~\eqref{e:second} are then tight by summation, using the column sums and the permutation. Write
\[
 X=x-a\one,\quad Y=y-a\one,\quad Z=X+Y,\quad W=z-a\one_{\B}.
\]
We have \(X,Y,Z\in U\) and \(Y=-AZ\). Subtracting the centered equations gives
\[
              0=(A'-A)Y+PZ+W=RZ+PZ+W .
\]
Thus \(Z_{w_{j+1}}=-RZ_{w_j}\) for \(j<L\). Since \(L\) is even and \(Z_{w_L}\le-\theta\), this forces \(Z_{w_1}>0\), contrary to~\eqref{e:ends}.
\end{proof}

\section{Missing the integer by one small quantity}\label{s:near}

\begin{lem}\label{l:near}
Deleting the first endpoint inequality permits total \(T\), with \(y_{w_1}\le 2a\). With both endpoints imposed there is a feasible point of total
\(T-\theta R^{1-L}\).
\end{lem}
\begin{proof}
On the interior prescribe
\[
                         Z_{w_j}=-\theta/(-R)^{L-j}.
\]
Extend to \(U\) by filling each omitted coordinate with the negative sum in that direction, successively along all directions. Equivalently, an entry with \(t\) omitted coordinates is \((-1)^t\) times the sum of its interior completions. This gives all line sums zero. Each absolute entry is at most the sum of the absolute interior entries, at most \(2\theta\).

Set \(Y=-AZ\), \(X=Z-Y\), \(W=-RZ-PZ\). The recurrence makes \(W\) vanish outside \(\B\), and its sum is zero. We have
\[
 \|Y\|_\infty\le 2m\theta,\quad \|X\|_\infty\le2(m+1)\theta,\quad
 \|W\|_\infty\le2(R+1)\theta .
\]
As \(R\le m\), these are below \(a/2\). Hence adding back the baselines gives nonnegative variables, with all the intended equalities except the first endpoint condition. Its excess is exactly \(\theta R^{1-L}\). Decrease \(x_{w_1}\) by this amount. No other left side can increase.
\end{proof}

\lead{The two uses of the border}
The missing coordinate values allow every interior assignment to be extended to zero line sums. The variables on \(\B\) absorb the remaining errors of the second family with aggregate error zero. Including \(w_L\) in \(\B\) leaves exactly \(L-1\) forced steps. Their sign matters. A positive lower bound at the last location would permit a negative initial deviation.

\lead{Graph consequence}
Suppose we implement these inequalities as in Section~\ref{s:compress}. Let \(B_0\) be the integer objective bound from the listed cliques and the total constraint. The maximum exists because the feasible packing polytope is compact. Lemmas~\ref{l:strict} and~\ref{l:near} yield
\begin{equation}\label{e:jump}
               0<B_0-\cf(G)\le \theta R^{1-L}.
\end{equation}
Delete in \(H\) the single edge from the first endpoint's prescribed vertex to \(x_{w_1}\). Both vertices have weight one. Its remaining variable neighbor \(y_{w_1}\) satisfies the relaxed bound by Lemma~\ref{l:near}. Thus \(\cf(G+e)=B_0\), since the listed and total cliques remain intact. The clique partition of Section~\ref{s:compress} is unchanged. Since the gap is below one, we get \(\chi(G)=\chi(G+e)=B_0\). If fold \(h\) saves even one color, then
\[
   h\cf(G)\le\chi_h(G)\le hB_0-1,\qquad h\ge R^{L-1}/\theta .
\]
A saving exists by the basic coloring argument of Section~\ref{s:pin}. This gives the same lower estimate for \(S(n)\) as for \(J(n)\).

\section{Realizing all rows with few extra vertices}\label{s:count}

\lead{Row certificates}
In~\eqref{e:first}, a variable from \(x\) or \(y\) can be absent only at a zero of \(A\). For a \(y\)-variable also retain a coordinate that certifies its index is different from \(i\). Of the three choices in Lemma~\ref{l:mask}, at least two can still be omitted. In~\eqref{e:second} use the appropriate matrix, \(A\) or \(A'\). For column index \(v\), membership can additionally come from \(i=v\) or \(i=\sigma^{-1}(v)\). Preserve one differing coordinate per required inequality. At most two of the three choices are excluded, leaving one coordinate that can be omitted. An absent \(z_v\) requires at most one differing coordinate.

The second family's right side is constant on each member of a partition into at most \(2k+1\) products. Partition the exterior according to the first omitted coordinate, and the interior other than \(w_L\) by the first coordinate differing from \(w_L\). Include \(\{w_L\}\) separately. Apply Lemma~\ref{l:compile} on each product and on the first family. The total, line, buffer and endpoint inequalities are imposed individually. There are \(2\sum_j m/d_j\) line inequalities.

\begin{prop}\label{p:size}
The graph in~\eqref{e:jump} can be taken of order
\[
                     2m+O\!\left(\frac{k^2 m\log m}{d_*}\right).
\]
\end{prop}
\begin{proof}
The row families take \(O(k^2m/d_*)\) prescribed vertices. The number of additional variables is \(|\B|=m-L+1\le1+\sum_j m/d_j\). All right sides lie strictly between zero and one, with \(T<1/k\). All prescribed numbers have denominators bounded by a fixed power of \(m\), since \(k\le m\) and \(h\le m\). Each therefore costs \(O(\log m)\) vertices including all copies. No array entry is duplicated.
\end{proof}

\lead{Why the omission property matters}
With a separate prescribed vertex for every main inequality, even one new vertex per row would consume a linear fraction of the available order. The three group tests make it possible to share projections. Their cost in the multiplier is exactly
\[
         R=\frac{Q}{2}(1-1/b)^6 .
\]
There is no need to approximate the solutions to the inequalities. The sign calculation is over a finite set, and the equalities and the strict gap are rational.

\section{Choosing the dimensions and the auxiliary budget}\label{s:budget}

\begin{proof}[Proof of Theorem~\ref{t:main}]
Let \(t=\log n\). Choose \(b\) to be the largest power of two at most \(t/(200\log t)\), and take \(k=3b+2\). For the first \(k-1\) coordinates take primes in \([t^{12},2t^{12}]\) in the required residue classes. Their product \(M\) is at most \(n^{1/2}\) for large \(n\). Take the last prime congruent to three modulo four in
\[
           \frac{n}{2M}\,[1-2t^{-3},1-t^{-3}].
\]
Both choices follow from the prime number theorem in fixed progressions with error \(O(x/\log^6 x)\) in the counting function~\cite{pnt}. For the last interval, the main term has order \((n/M)/t^4\).

We have \(d_*\ge t^{12}\), \(m=\frac n2(1-O(t^{-3}))\),
\(m-L\le km/d_*\), and \(1\le Q/m\le\exp(k/d_*)\le2\). Proposition~\ref{p:size} uses at most \(n\) vertices. Add isolated vertices to the coloring graph to reach order \(n\) without changing \(\cf(G)\), \(\cf(G+e)\), or \(\chi_h(G)\). From~\eqref{e:jump},
\begin{align*}
 \log J(n)&\ge (L-1)\log R-\log\theta\\
 &\ge (L-1)\big(\log(m/2)+6\log(1-1/b)\big)\\
 &\ge \frac n2\log(n/4)-O(n\log t/t).
\end{align*}
Since \(\log D(n)=\tfrac n2\log(n/4)+O(\log n)\), the result follows.
\end{proof}

\lead{An exact budget formula}
Fix a positive integer $h$. Write \(\alpha\) for independence number and \(\boxtimes\) for strong product. For a nonempty graph \(H\), the largest \(\alpha(H\boxtimes W)\) with \(\alpha(W)\le h\) equals
\begin{equation}\label{e:budget}
       \max\{\textstyle\sum_v z_v:z\in\mathbb Z_{\ge0}^{V(H)},
                       \ z(C)\le h\text{ for every clique }C\text{ of }H\}.
\end{equation}
This is the integer packing version of the classical multiplier formula~\cite{ros,hales,acin,taz}. In a product code, count the tokens of each \(H\)-label. Over any clique they project to distinct independent vertices of \(W\). Conversely take \(z_v\) independent copies of vertex \(v\) of \(\overline H\), with complete bipartite adjacency over each edge. The diagonal code realizes the sum and the independence number of the auxiliary graph is the maximum clique load.

Consequently the least budget attaining ratio \(\cf(\overline H)\) is the smallest common denominator of an optimal packing. It lies between \(\den\cf(\overline H)\) and \(D(|H|)\). For the smallest order of an attaining \(W\), the same bounds hold with an extra factor \(|H|\) on the upper side. Both maxima over \(n\)-vertex \(H\) have the logarithmic expansion of Theorem~\ref{t:main}.
For example, let $H$ be the disjoint union of two five-cycles.
The optimal packing has value $5$ and every coordinate equals
$1/2$. Indeed, all edge constraints are tight by summation, and
oddness fixes the entries. Thus the value has denominator one,
whereas the least attaining budget is two.

\section{A transfer to induced matchings}\label{s:matrix}

For a Boolean matrix \(A\) let \(Q(A)\) be the largest order of a permutation submatrix. For fixed \(B\) put \(F_B(h)=\max_{Q(A)=h}Q(A\otimes B)\) with Kronecker product. Let \(\tau(B)\) be the maximum nonnegative weight on the ones of \(B\) with load at most one on each all-one rectangle.
Here $h$ is a positive integer. The induced-matching interpretation
of nonnegative subrank is given in \cite[Theorem~3.9]{CLT}.
Linear programming duality identifies $\tau(B)$ with the
fractional rectangle covering number. We address the first
attaining budget and the eventual period of the gap.

\begin{thm}\label{t:matrix}
For every large \(n\) there is a square Boolean matrix \(B\) of order at most \(n\) for which the least positive budget attaining \(F_B(h)=h\tau(B)\) and the least eventual period of \(h\tau(B)-F_B(h)\) both lie in
\[
       [D(n)\exp(-O(n\log\log n/\log n)),\ nD(n)].
\]
\end{thm}
\begin{proof}
Use the graph \(H\) of Section~\ref{s:count} before padding. Take an optimal packing vertex with common denominator \(d_0\le D(n)\). Retain its positive support, preserving the optimum by zero extension. A vertex of value one is now isolated. Delete all such vertices, subtracting an integer. Write \(p\) for the remaining packing, \(0<p_v<1\), and \(d\) for the unchanged denominator of its total.

Cover the directed versions of the edges of the remaining graph by rectangles \(R\times S\) with disjoint sides. Within the variable clique use both cuts for every binary position of distinct vertex names, omitting empty cuts. For every other vertex use the two directed stars. Neither side contains a clique of load one. For the cuts this follows from positivity on the other side, and for the stars a clique in the neighborhood can be extended by the center.

Begin with the closed adjacency matrix. For each rectangle add one private index \(g\) and fill \((R\cup\{g\})\times(S\cup\{g\})\). If there are \(l\) such rectangles, then \(\tau(B)=l+\sum p_v\). The enlarged rectangles cover everything except the original loops, which satisfy the clique bounds. Conversely put \(p\) on these loops and one on each private loop. No private loop shares a rectangle with another loop. The extra \(O(\log m+k^2m\log m/d_*)\) indices fit the unused order in the preceding proof.

In a product matching, tokens labelled in any one rectangle of \(B\) project to a permutation submatrix of \(A\). Dividing label counts by \(h\) proves the upper bound and forces \(d\mid h\) at equality. For equality take \(h_0=nd_0\). Use one index per token, representing loops according to their weights scaled by \(h_0\). Put ones in \(A\) on the diagonal and at pairs whose labels form a zero of \(B\). Use the corresponding diagonal tokens in the product. Any private loop alone gives \(Q(A)\ge h_0\). Such a loop exists since the remaining packing value is nonintegral.

In a matching of \(A\), diagonal labels are mutually adjacent in both directions. At most \(n\) off-diagonals occur since their row labels must be distinct. A diagonal label set of weight below one leaves at least \(h_0/d_0=n\) places. At weight one, every off-diagonal pair would have its row label pointing to every used loop label, and its column label reached from all of them. For a private loop these two neighborhoods form a complete rectangle by construction. For an original tight clique no further original common neighbor exists, and no private extension is possible by the side condition above. In either case no off-diagonal entry can coexist with the diagonal tokens. Thus \(Q(A)=h_0\).

By block sums, \(F_B(t+h_0)\ge F_B(t)+h_0\tau(B)\). The nonnegative gap is nonincreasing on each residue class and takes values in \(d^{-1}\mathbb Z\). It eventually stabilizes there. Any eventual period \(p'\) has \(p'\tau(B)\) integral, so \(d\mid p'\). This proves both bounds.
\end{proof}

\section{A loss in the determinant bound}\label{s:loss}

The lower construction determines the linear term. We now ask
how closely a coloring can approach the determinant bound itself.
There are two restrictions on its columns. Adjacent vertices
cannot both occur, as used in the covariance argument of
Xu and Zhu \cite[Proposition~2.3]{xz}. For a maximal independent
set, every vertex omitted from the column also needs a neighbor
in that column. The second restriction applies even when only
some of the rows are used to compute the determinant.

\begin{prop}\label{prop:loss}
There is an absolute $c>0$ such that for all sufficiently large $n$,
every square submatrix $A$ of the vertex versus maximal independent
set incidence matrix of a simple graph on $n$ vertices satisfies
\[
 |\det A|\le D(n)\exp\!\big(-c\,n^{3/4}(\log n)^{1/4}\big).
\]
The same bound holds for $\sd(n)$, $J(n)$ and $S(n)$.
\end{prop}

\begin{proof}
Take a nonsingular submatrix with row set $T$ of size $t$, and
write $I_1,\ldots,I_t$ for its columns as sets in the full graph.
In this proof put
\[
 N=t+1,\quad L=\log\frac{D(t)}{|\det A|},\qquad
 K=1+\log\frac{D(n)}{|\det A|}.
\]
We have $0\le L<K$. It suffices to consider
$K\le n^{3/4}(\log n)^{1/4}$. Indeed, larger $K$ gives the claim
directly after decreasing $c$. Since
$\log(D(j)/D(j-1))=\frac12\log j+O(1)$, summation over
$t<j\le n$ first gives $t>n/2$ and then $n-t=O(K/\log t)$.

\smallskip
\noindent\textit{A cover of the zeros.}
Sample uniformly from the columns of $A$ and one additional zero
column. Denote the entry means by $p_i$ and the covariance matrix
by $\Sigma$. Prepend a constant one to the random vector. The
determinant of its second moment matrix is $(\det A)^2/N^N$.
Taking the Schur complement of the constant coordinate yields
$4^t\det\Sigma=e^{-2L}$. For adjacent rows $i,j$ the two entries
cannot both be one. Their covariance determinant is
$p_ip_j(1-p_i-p_j)\le1/27$. Applying the block determinant
inequality for positive matrices to the pairs of a maximal
matching of size $s$ in $G[T]$ and the leftover singletons, and
then to all singletons separately, gives
\[
 e^{-2L}\le(16/27)^s,\qquad
 \sum_{i\in T}\log\frac{1}{4p_i(1-p_i)}\le2L.
\]
Let $U$ consist of the unmatched vertices in $T$. It is an
independent set, and $Y=V(G)\setminus U$ has size $O(K)$.
By maximality of each $I_j$ in the full graph, the zeros in
the rows of $U$ are exactly the union of the rectangles
\[
 R_x\times C_x=(N_G(x)\cap U)\times\{j:x\in I_j\},\qquad x\in Y .
\]
Including the vertices outside $T$ is essential for this cover.

\smallskip
\noindent\textit{Controlling the number of rectangles.}
Write $\mathcal J$ for an all-ones matrix. Border $\mathcal J-2A$
above and to the left by ones and divide by $\sqrt N$. The
singular values $\sigma_i$ of this normalized matrix satisfy
$\sum_i\sigma_i^2=N$ and $\prod_i\sigma_i=e^{-L}$. Hence
\[
 \sum_i(\sigma_i-1)^2
 \le\sum_i(\sigma_i^2-1-2\log\sigma_i)=2L .
\]
Replace the singular values by ones, keeping the singular vectors.
Restricting the orthogonal matrix so obtained to the original block
gives
\[
 \mathcal J-2A=\sqrt N Q+F,\qquad
 \|Q\|_{\rm op}\le1,\qquad\|F\|_{\rm F}^2\le2NK,
\]
where the last norm is Frobenius. The sum of the signs has
absolute value at most $t\sqrt N(1+\sqrt{2K})=o(t^2)$.
Thus there are $(1/2+o(1))t^2$ zeros in $A$.

Put $H=256K$. Retain rows from $U$ and all columns, subject in
each case to a squared row or column norm in $F$ of at most $H$.
The norm test removes at most $N/128$ indices on each side.
The retained block still has $\Omega(t^2)$ zeros.

If $c_x=|C_x|>4H$ before restriction, every retained row
$i\in R_x$ satisfies
$\sqrt N\sum_{j\in C_x}Q_{ij}\ge c_x-\sqrt{Hc_x}>c_x/2$.
Since $\|Q\mathbf1_{C_x}\|_2^2\le c_x$, this permits at most
$4N/c_x$ such rows. Discard all these wide rectangles at a total
cost of $O(NK)=o(t^2)$ cells. For each remaining $x\in T$ indexing
a rectangle, $p_x=c_x/N\le4H/N$. The assumed bound on $K$ gives
$\log(1/(4p_x(1-p_x)))\gtrsim\log t$. By the singleton estimate
there are $O(K/\log t)$ such vertices. Adding $n-t$ for vertices
outside the minor leaves at most $k=O(K/\log t)$ rectangles.

\smallskip
\noindent\textit{Counting overlaps.}
On the retained block set $W=(F-\frac14\mathcal J)_+$ entrywise.
Each row and column has sum at most $H$ and squared norm at most
$H$, since $(z-1/4)_+\le\min(z^2,|z|)$. On a remaining nonempty
restricted rectangle $R\times C$ with $r=|R|$, $b=|C|$ we have
$W\ge\frac34\mathcal J-\sqrt N Q$ entrywise. Ignore those pairs
$(i,j)$ in this rectangle for which
\[
 \sqrt N\Big|\sum_{v\in C}Q_{iv}\Big|>b/4
 \quad\hbox{or}\quad
 \sqrt N\Big|\sum_{u\in R}Q_{uj}\Big|>r/4 .
\]
The operator norm bound removes at most $16N$ cells for each test,
hence $O(Nk)=o(t^2)$ in all, even counting multiplicities.

For a surviving pair put $a=(W_{iv})_{v\in C}$ and
$d=(W_{uj})_{u\in R}$, as column vectors. Their sums are at least
$b/2$ and $r/2$, respectively, and both Euclidean norms are at
most $\sqrt H$. By nonnegativity and the bound on $Q$,
\[
 (WW^\top W)_{ij}\ge d^\top W_{R,C}a
        \ge 3rb/16-\sqrt N H.
\]
Assign each of the $M=\Omega(t^2)$ distinct surviving cells
to one rectangle in which it survives. Write $m_x$ for the
assigned counts. Since $m_x\le rb$ in its rectangle,
\begin{align*}
 \frac{3M^2}{16k}
 &\le \frac3{16}\sum_x m_x^2\\
 &\le \mathbf1^\top WW^\top W\mathbf1+M\sqrt N H
  \le t H^3+M\sqrt N H .
\end{align*}
Here the last step uses the bounds on all row and column sums.
Consequently $t^3\log t=O(K^4+t^{3/2}K^2)$. This implies
$K\gtrsim t^{3/4}(\log t)^{1/4}$, as required.

Finally choose a basic optimal fractional coloring using only
maximal independent sets. This is possible because extending a
color class preserves feasibility. Select independent tight vertex
rows on the positive columns. The determinant of their square
minor clears all coordinate denominators. Hence it also bounds
the denominator of the optimum and supplies an attaining fold.
When a strict saving is possible, this fold already saves a
color. Together with $J(n)\le\sd(n)$ this proves the remaining
assertions.
\end{proof}

\section{Verification and scope}

\lead{A finite check}
With \(b=2\) take side lengths \(5,5,3,3,3,3,3,3\). There are \(m=18{,}225\) positions, \(L=1{,}024\) interior positions, and \(17{,}202\) buffer variables. The common row count is \(216\). The character product gives \(Q=102{,}400\) and the recurrence multiplier is \(800\). In this check \(Q>2m\). The estimates of Lemma~\ref{l:near} still hold with \(R=800<m\).

The program \texttt{second.py} multiplies by the Boolean tests using the sign and group rules, independently of the asserted scalar action. It checks every main row and every line, using integers in units of \(\theta/R^{L-1}\). Exactly one unit is lost in the feasible perturbed assignment. Negating the unperturbed deviations gives a feasible solution of full total with the last condition reversed to \(Z_{w_L}\ge\theta\). This checks the endpoint sign. The program additionally checks the omission rule on all local sign patterns for \(b=2,4\).

A separate bit-set computation intersects the projection neighborhoods for all 72,900 combinations of a row, an array and an inequality family in the example. The explicit binary implementation counts 323,314,125 graph vertices. This example tests the mechanism on compact data. We did not expand that graph or compute its exact chromatic LP.

\lead{Formal checks}
Lean proves the local character identities, the mask coefficient by translation invariance, and the omission lemma with two extra singletons. The prime-indexed statements \texttt{Family.strict\_deficit} and \texttt{Family.near} take the ordering and its elementary properties as inputs. The incidence argument and the estimate after reduction of a rational fraction are also checked. The graph implementation, asymptotic estimates, matrix transfer and the determinant bound in Proposition~\ref{prop:loss} rely on the proofs above.

\lead{What is being estimated}
The proof uses the gap to an integer. It does not require computing the actual optimal fractional coloring of the large graph. In particular the constructed small gap gives a lower bound on the reduced denominator, with no assumption that an optimal basic solution retains its denominator after summation. The matrix transfer uses a positive optimal packing after restriction to its support. The denominator there is a necessary divisor of every attaining budget. The minimum may depend on the coordinates of the packing.

\lead{Comparison with the nearest construction}
Etz and Gray \cite{companion} already use zero line sums, a
border, and a chain of equations on interior positions. In the
two-dimensional array in their Theorem~15 the displayed multiplier
is $q^2$ for $(4q-1)^2$ positions. Their Theorems~22 and~28 also
use higher-dimensional arrays and cancellation of sign products
in different settings. Here the three deletion tests leave enough
coordinates to share row constraints. Sharing terms between
\eqref{e:first} and \eqref{e:second} then raises the multiplier
per array position to $1/2$ in the limit. It remains to determine
the optimal linear term under a fixed maximum degree or a fixed
starting value.

\lead{Research methods}
OpenAI Codex assisted in constructing the examples, checking the
literature, developing proofs, drafting the manuscript and writing
the supporting programs. The author assumes responsibility for the results.
The computations illustrate the arguments. The mathematical proofs
are given in the text.

\section{Three conjectures}\label{sec:future}
The first problem asks for a moderate improvement in a sparse
packing bound. The second asks how long a three-colorable graph
of small degree can resist saving one color. The last problem, a
challenge for AI-assisted mathematics, concerns the loss forced
by the geometry of maximal independent sets.

\begin{conjecture}[A subcubic complement]\label{c:den-subcubic}
For \(b(n)=\max\{\den\cf(\overline H):|H|=n,\ \Delta(H)\le3\}\),
\[
                        \limsup_{n\to\infty} b(n)^{1/n}<3^{1/8}.
\]
\end{conjecture}

Here the degree bound concerns the graph used for packing.
The proposed threshold comes from the determinant estimate for
three distinct components below. Restrict an
optimal packing vertex to its positive support and remove isolated
vertices, which contribute integers. Two triangles sharing
an edge would have central vertices
with identical closed neighborhoods. Their weights could be perturbed in opposite
directions, since a clique containing just one of the two could be
enlarged and hence has slack. Triangles are therefore vertex-disjoint
by the degree bound. Along tight edges the
weights alternate between \(x\) and \(1-x\). An odd cycle of tight
edges fixes them at \(1/2\). If the tight edges give \(m\) bipartite
components, counting isolated vertices, extremality gives \(m\)
independent tight triangle equations on their parameters.

The \(3m\) vertices of these triangles have tight-edge degree at
most one. In a bipartite component with \(s\) such vertices,
counting edges in a spanning tree requires at least \(s-2\) other
vertices. In a nonbipartite component an extra edge raises this to
\(s\). Thus \(4m\le n\). If no selected triangle uses a bipartite
component twice, Hadamard's inequality gives a denominator at most
\(2\cdot3^{m/2}\). In general a coefficient of absolute value three
fixes a parameter in \(\frac13\mathbb Z\). After these substitutions
the row norms are at most \(\sqrt5\), giving \(6\cdot5^{m/2}\).
One must both sharpen the distinct-component estimate
and control how frequently a component can supply two entries of a
triangle.

For comparison, \(b(13k-1)\ge5^k\) for all \(k\ge1\). This
gives a lower rate \(5^{1/13}\approx1.1318\), close to
\(3^{1/8}\approx1.1472\).
Adding isolated vertices to \(H\) preserves the denominator. Make
\(k\) blocks with local cliques
\[
 abA,\quad dBe,\quad DEw,\quad La,\quad Rb,\quad Cd,\quad
 eE,\quad AF,\quad BF,\quad DF,\quad LC,\quad RC.
\]
Letters denote distinct vertices in each block. Delete \(w\) from
the last block, and add the edge \(w_{i-1}L_i\) for \(2\le i\le k\).
These cliques, including the shortened last one, are exactly the
maximal cliques, and the maximum degree is three. In block \(i\)
put \(x=(1-5^{i-k-1})/2\), \(y=1-2x\), \(z=x-y\).
The packing weights on
\((a,b,A,d,B,e,D,E,L,R,C,F,w)\) are
\[
 (x,x,y,1-x,y,z,y,1-z,1-x,1-x,x,1-y,5x-2).
\]
Omit the last entry when absent. All maximal cliques are tight.
For a matching fractional clique cover put \(v_0=0\),
\(v_i=(1+v_{i-1})/5\). With \(v=v_i\), \(u=1-2v\), give the
displayed cliques in order the weights
\[
 (1-u,1-v,1-v,u,u,v,v,u,v,v,1-u-v_{i-1},1-u).
\]
Give \(w_{i-1}L_i\) weight \(v_{i-1}\). All weights are nonnegative
and every vertex has coverage one. Each block contributes \(5+x\),
so the optimum is \(11k/2-(1-5^{-k})/8\). The first block contributes a reduced denominator
\(5^k\), and all later denominators divide \(5^{k-1}\).

\begin{conjecture}[The first saving at degree four]\label{c:den-three}
For some \(c>0\) and infinitely many \(n\), a graph \(G\) on \(n\)
vertices with \(\Delta(G)\le4\) and \(\chi(G)=3\) has finite first
saving fold at least \(n^{cn}\).
\end{conjecture}

If \(\delta=3-\cf(G)>0\), the first saving fold lies between
\(1/\delta\) and \(\lfloor n/\delta\rfloor+1\). For the upper
bound, scale a basic optimal coloring by the proposed fold and
round its at most \(n\) positive weights up. Thus the question is
how closely such graphs can approach three from below.

Four is the first possible degree bound. A triangle precludes any
saving, and triangle-free subcubic graphs have fractional chromatic
number at most \(14/5\)~\cite{dsv}. At degree four even planar
examples have \(\delta=3/(n+1)\) for infinitely many orders,
and this is sharp in the planar class~\cite{dsvplanar}.
The degree-four construction of Etz and Gray~\cite{companion}
can delay exact attainment at fractional value three. Its use of
triangles prevents the strict saving required here.

\begin{conjecture}[Zero rectangles and determinant loss]\label{c:den-loss}
For every $0<\delta<1$ there is a $c_\delta>0$ such that, for all
sufficiently large $t$, every $t$-by-$t$ zero-one matrix $A$ whose
zero set is a union of at most $t^{1-\delta}$ rectangles satisfies
\[
                   |\det A|\le D(t)\exp(-c_\delta t).
\]
A rectangle is $R\times C$ for arbitrary sets of row and column
indices. The rectangles may overlap.
\end{conjecture}

This asks how much maximality alone costs. For a nonsingular
incidence minor in Proposition~\ref{prop:loss}, put
$K=1+\log(D(n)/|\det A|)$. When $K=o(n)$ we have $t\sim n$.
The unmatched rows have their zeros covered by $O(K)$ neighbor
rectangles, and each of the $O(K)$ matched rows needs at most one
more rectangle. The conjecture would therefore give
$\log(D(n)/\sd(n))\ge n^{1-\epsilon}$ for every fixed
$\epsilon>0$ and all large $n$. Replacing $t^{1-\delta}$ by
$o(t)$ would fail. Theorem~\ref{t:main} and Cramer's rule give
minors with $K=o(n)$, hence with such covers and logarithmic
determinant loss $o(t)$.

Conversely, given a cover $R_x\times C_x$, add one vertex $x$
per rectangle to the independent row vertices and join it precisely
to $R_x$. For column $j$ take the rows where $A_{ij}=1$ together
with all $x$ for which $j\in C_x$. This set is independent and
already dominates every omitted row. Extending it to maximality
preserves its column. Thus a counterexample would give large
incidence minors even in bipartite graphs, whose fractional
chromatic numbers are integral. It would leave open the additional
cost of optimality and reduction of the fraction.

There is an equivalent spectral test. Write $S=\mathcal J-2A$,
where $\mathcal J$ is all ones. The conjecture for all $\delta$
says that if the sum of the singular values of $S$ is
$(1-o(1))t^{3/2}$, the zeros of $A$ require $t^{1-o(1)}$
rectangles. Indeed, determinant loss $o(t)$ on the logarithmic
scale gives this singular-value sum by the orthogonal approximation
in Proposition~\ref{prop:loss}. Conversely, if the sum is that large,
the singular values $s_i$ in decreasing order satisfy
$\sum_i(s_i-\sqrt t)^2=o(t^2)$. There is an $r=t-o(t)$ with
$s_{r+1}\ge(1-o(1))\sqrt t$. Since $2A$ differs from $-S$ by a
rank-one matrix, its first $r$ singular values are at least
$s_{r+1}$. Cauchy--Binet gives an $r$-rowed minor of $A$ of
absolute determinant at least
$(s_{r+1}/2)^r/\binom tr\ge D(r)\exp(-o(r))$.
Restricting a cover to this minor preserves a polynomial saving.

For example, the conjecture holds along any sequence in which the
rows form $\prod_j[d_j]$, $\min_j d_j\to\infty$, and each $R_x$
is obtained by fixing some coordinates. Otherwise we could take
$S=\sqrt t\,U+F$ with $U$ orthogonal and $\|F\|_{\rm F}=o(t)$.
There are then $(1/2+o(1))t^2$ zeros. Rectangles with fewer than
$t^{\delta/2}$ rows account for $o(t^2)$ cells. Let $P_j$ average
over the $j$th coordinate. At every zero in a remaining rectangle,
$(P_jS)_{iv}=1$ for its free coordinates, whose total
$\log d_j$ is at least $(\delta/2)\log t$. Hence
\[
  (\delta/4-o(1))t^2
  \le \sum_j\frac{\log d_j}{\log t}\|P_j S\|_{\rm F}^2
  \le \frac{2t^2}{\min_j d_j}+2\|F\|_{\rm F}^2=o(t^2),
\]
using $\operatorname{rank}P_j=t/d_j$. Arbitrary neighbor sets
need not share any coordinate system. The overlap estimate in
Proposition~\ref{prop:loss} counts paths through those sets, but
does not force a fixed fraction of the squared error needed here.


\begin{thebibliography}{99}
\small\raggedright
\bibitem{acin}
A.~Acín, R.~Duan, D.~E.~Roberson, A.~B.~Sainz and A.~Winter.
\href{https://arxiv.org/abs/1505.01265}{A new property of the Lovász number and duality relations between graph parameters}.
\emph{Discrete Applied Mathematics} 216(3), 489--501, 2017 (arXiv:1505.01265). Theorem 6.

\bibitem{atv}
N.~Alon, Z.~Tuza and M.~Voigt.
\href{https://doi.org/10.1016/S0012-365X(96)00159-8}{Choosability and fractional chromatic numbers}.
\emph{Discrete Mathematics} 165--166, 31--38, 1997.

\bibitem{bhks}
M.~Bonamy, K.~Hylasová, T.~Kaiser and J.-S.~Sereni.
\href{https://doi.org/10.37236/14524}{Lower bound on the maximum denominator of fractional chromatic numbers}.
\emph{Electronic Journal of Combinatorics} 33(2), P2.38, 2026.

\bibitem{cgj}
V.~Chvátal, M.~R.~Garey and D.~S.~Johnson.
\href{https://doi.org/10.1016/S0167-5060(08)70329-7}{Two results concerning multicoloring}.
\emph{Annals of Discrete Mathematics} 2, 151--154, 1978.

\bibitem{eg}
N.~Etz and J.~Gray.
\href{https://doi.org/10.5281/zenodo.25314886}{Superexponential denominators of fractional chromatic numbers}.
Preprint, December 2026.

\bibitem{companion}
N.~Etz and J.~Gray.
\href{https://github.com/eidetic-arithmetic/marked-colorings/blob/750cf750e2fa3d52501b520a34c1a4bf31d3ae73/research-drafts/sharp-denominators-2026-12-26/cost.tex}{The cost of a marked coloring}.
Research draft, December 2026. See especially
\href{https://github.com/eidetic-arithmetic/marked-colorings/blob/750cf750e2fa3d52501b520a34c1a4bf31d3ae73/research-drafts/sharp-denominators-2026-12-26/tensor-denominator.tex}{the tensor construction},
\href{https://github.com/eidetic-arithmetic/marked-colorings/blob/750cf750e2fa3d52501b520a34c1a4bf31d3ae73/research-drafts/sharp-denominators-2026-12-26/higher-tensor.tex}{higher dimensions},
\href{https://github.com/eidetic-arithmetic/marked-colorings/blob/750cf750e2fa3d52501b520a34c1a4bf31d3ae73/research-drafts/sharp-denominators-2026-12-26/constant-degree.tex}{the fixed-degree construction},
\href{https://github.com/eidetic-arithmetic/marked-colorings/blob/750cf750e2fa3d52501b520a34c1a4bf31d3ae73/research-drafts/sharp-denominators-2026-12-26/four-linear.tex}{degree four} and
\href{https://github.com/eidetic-arithmetic/marked-colorings/blob/750cf750e2fa3d52501b520a34c1a4bf31d3ae73/research-drafts/sharp-denominators-2026-12-26/subcubic-sharp.tex}{degree three}.

\bibitem{fisher}
D.~C.~Fisher. \href{https://doi.org/10.1002/jgt.3190200403}{Fractional colorings with large denominators}.
\emph{Journal of Graph Theory} 20(4), 403--409, 1995.

\bibitem{hales}
R.~S.~Hales.
\href{https://doi.org/10.1016/0095-8956(73)90014-2}{Numerical invariants and the strong product of graphs}.
\emph{Journal of Combinatorial Theory, Series B} 15(2), 146--155, 1973.

\bibitem{pnt}
K.~S.~Kedlaya. \href{https://kskedlaya.org/ant/chapter-11.html}{Notes on analytic number theory}.
Chapter 11, Theorem 11.5, Siegel--Walfisz.

\bibitem{ros}
M.~Rosenfeld.
\href{https://doi.org/10.2307/2035288}{On a problem of C.~E.~Shannon in graph theory}.
\emph{Proceedings of the American Mathematical Society} 18(2), 315--319, 1967.

\bibitem{taz}
M.~Taziki.
\href{https://arxiv.org/abs/2311.16390}{Relative fractional packing number and its properties}.
Preprint, 2023. Definition 3 and Theorem 14.

\bibitem{xz}
X.~Xu and X.~Zhu.
\href{https://arxiv.org/abs/2610.41771v2}{Bounds on the maximum denominator of fractional chromatic numbers}. Preprint, November 2026.
\bibitem{CLT}
Y.~M.~Chee, Q.~T.~Le and H.~Ta.
\href{https://arxiv.org/abs/2308.07187v3}{On the asymptotic nonnegative rank of matrices and its applications in information theory}.
Preprint, arXiv:2308.07187v3, 2024.

\bibitem{dsv}
Z.~Dvo\v r\'ak, J.-S.~Sereni and J.~Volec.
\href{https://arxiv.org/abs/1301.5296}{Subcubic triangle-free graphs have fractional chromatic number at most \(14/5\)}.
arXiv:1301.5296 (2013).

\bibitem{dsvplanar}
Z.~Dvo\v r\'ak, J.-S.~Sereni and J.~Volec.
\href{https://doi.org/10.37236/4135}{Fractional coloring of triangle-free planar graphs}.
\emph{Electron. J. Combin.} \textbf{22}(4) (2015), P4.11.
\end{thebibliography}
\end{document}